\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype}

\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\PaperTitle{A second finite stability switch on a contact arc of symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{25 November 2026}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\BM}{d_{\mathrm{BM}}}
\newcommand{\G}{\mathcal G}
\begin{document}
\PaperTitleBlock
\begin{abstract}
On a contact arc of symmetric decagons, we ask which deformation moves farthest from a specified four-contact reference $B_h$ after optimal linear alignment, for the same loss of centering gap from $B_h$. At hexagon distance excess $h=1/128$, as the normalized deficit increases from $0.249$ to $0.271$, the maximizing radius first changes from decreasing pure radius to decreasing split radius, then to increasing split radius. The three pairwise equality curves meet exactly once at $1/h=118.8319503981\ldots$. The three tied decagons are pairwise linearly inequivalent. The fixed-distance comparison covers every radius on the arc. The continuation compares four branches on a wider rectangle, with full-arc coverage again near the three-way tie as specified below.

\end{abstract}
\PaperAssuranceStatus{These computer-assisted results are provisional. AI reviewers reconstructed the argument and reproduced the finite and interval calculations. The conclusions depend on the geometric reductions and the software implementing them. Qualified human mathematical examination and formal verification are undocumented.}

\section{The two switches}
For an origin-symmetric convex body $K$ in the plane write $\|v\|_K=\inf\{t>0:v\in tK\}$. The vertex index $V(K)$ is the infimum of $\sum_{v\in\operatorname{ext} Q}\|v\|_K$ over finite enclosing polygons $Q$ \cite{BL}.\footnote{Remark 2 after Theorem 4.1 of the arXiv edition of \cite{BL} attributes vertex index 6 to the affine-regular hexagon. The predecessor results used in \cite{extrem} give $V(H)=W(H)=3+2\sqrt2$. The strict upper bound below 6 can be seen directly. Put $a=(1+\sqrt2/2,1/2+\sqrt2/4)$ and $b=(0,(1+\sqrt2)/2)$. The sums of the absolute coefficients of $(1,0),(1,1),(0,1)$ in the basis $(a,b)$ are $1,1,2(\sqrt2-1)$, respectively. Thus $\operatorname{conv}\{\pm a,\pm b\}$ contains $H$ and costs $2(\|a\|_H+\|b\|_H)=3+2\sqrt2$. Our finite enclosure comparison uses the bounds in Section~\ref{sec:global}.} Restricting the infimum to enclosing parallelograms centered at the origin defines $W(K)$. The difference $\G(K)=W(K)-V(K)$ is the centering gap. We use the untranslated linear distance
\[
 \BM(P,Q)=\inf\{d\ge1:P\subset A Q\subset dP,\ A\in {\rm GL}_2(\mathbb R)\}.
\]
Fix $H=\{(x,y): |x|,|y|,|y-x|\le1\}$. Let $B_h$ be the stationary four-contact decagon of \cite[\S5.1, (35)--(39)]{extrem}, also used in \cite{switch}, specified in Section~\ref{sec:family}, at distance $1+h$ from $H$. For another decagon $K$ at the same distance set
\begin{equation}\label{budget}
 e_B=\G(B_h)-\G(K),\qquad \tau=e_B/h^6,\qquad D(K)=(\BM(K,B_h)-1)/h^4 .
\end{equation}
Thus two points on the same budget line have the same actual gap. Each body's displacement uses its own best alignment with $B_h$.

The finite experiment in \cite[\S6]{switch} suggests a reversal between the two ways to release a split contact. To compare them one must allow the radius to change in either direction. In Section~\ref{sec:family} we keep the cap, the endpoint gauge and the equality of the two centered costs; the split contact can open. At fixed $h,\tau$, the resulting connected arc runs between two zero-release endpoints. Denote the decreasing and increasing pure-radius endpoints by $R$ and $R_+$, and the two interior stationary split branches by $P$ (decreasing radius) and $S$ (increasing radius). Write $D_X=D(X)$ for the score of a branch body at the given parameters. Directions are measured from the radius of $B_h$.

\begin{theorem}[Full arc at a fixed distance]\label{th:fixed}
At $h=1/128$, over every radius of this arc for $0.249\le\tau\le0.271$, the maximizer of $D$ passes from $R$ to $P$ to $S$. The respective switch budgets lie in
\begin{align*}
 0.25011116239662052899&<\tau_{RP}<0.25011116239662052901,\\
 0.26404547668141384500&<\tau_{PS}<0.26404547668141384502.
\end{align*}
On each open winning interval the maximizing radius is unique; the same single winner holds at each outer endpoint of the budget window. At either switch precisely the two adjacent winners attain the maximum.
\end{theorem}

\begin{theorem}[Continuation and tie]\label{th:moving}
In $1/128\le h\le1/112$, $0.219\le\tau\le0.272$, the three pairwise equality curves of $R,P,S$ meet exactly once. Their common point satisfies
\[
\begin{split}
118.8319503981161823&<1/h_\dagger<118.8319503981161824,\\
0.23953604698004516621&<\tau_\dagger<0.23953604698004516622 .
\end{split}
\]
Among $R,R_+,P,S$, increasing the budget gives $R,P,S$ successively for $h<h_\dagger$ and a direct transition from $R$ to $S$ for $h>h_\dagger$. The three shapes at the common point are pairwise linearly inequivalent. On each equality curve for $1/119\le h\le1/118$ this branch comparison gives the maximum over the whole contact arc. The same full-arc conclusion holds in a neighborhood of the common point of unspecified width.
\end{theorem}

One might instead measure the deficit from the maximum gap among \emph{all} decagons on the distance level. The small-distance identification of that maximizer in \cite[Theorem~1.1]{extrem} has no effective cutoff covering these values of $h$. We use the explicit reference in \eqref{budget} throughout. Excluding off-family decagons at the displayed distances remains open.

The proof follows one equal-budget arc. First we certify that its polygons have the prescribed distance to the hexagon and that their enclosing polygons realize the actual gaps. We next minimize the alignment cost to $B_h$ separately for each proposed winner. For any intermediate radius, a single feasible alignment that falls below a winner at the same budget rules it out. Finally, we continue the three equality curves and order their derivatives to exclude a second intersection.

\section{The contact surface and the equal-budget arc}\label{sec:family}
The following coordinates specify the family and the equations used to follow it. Put
\[
 u=1+p-hp/s,\quad d=\Gamma hu/(1+\Gamma p),\quad
 E=(1+h,d),\quad U=(p,u),
\]
\[
 C=(1-h^2/(1-d),1+h),\quad J=(-s,1+h-s),\quad
 w=-E+gh(E+\Gamma U),\quad g=(1+h+\Gamma p)^{-1}+k .
\]
Take the cyclic half-list $E,C,U,J,w$ together with its negatives. The release variable is $k$. In particular $w=-e_1$ at $k=0$, and its displacement on opening the contact is exactly $hk(E+\Gamma U)$. The outer contacts are $E$ on $x=1+h$, $C$ on $y=1+h$, and $J$ on $y-x=1+h$. The inner contacts are $(1,1)$ on $EC$, $(0,1)$ on $UJ$, and $-e_1$ on the segment from $-E$ to $w$. Indeed $-e_1=-E+h(E+\Gamma U)/(1+h+\Gamma p)$, and increasing $k$ extends that segment past the same contact point.

In the frame $(E,U)$ write $C=(A,\xi )$ and $J=(x,y)$. The radius $Z$ is the sum of the two corner parameters $Q,S$ of the unrestricted trial quadrilateral in \cite[\S2.3, (7)--(8)]{extrem}. It measures position on the contact surface. On the endpoint branch $(Q,S)=(1,Z-1)$. Impose
\begin{align}
 (Z-1)(\Gamma A-\xi )&=\Gamma,\label{cap}\\
 (yA-x\xi )(1+(A-\xi )(Z-1))&=yAZ,\label{gauge}\\
 W_d&=W_{\rm alt}.\label{ctr}
\end{align}
In the notation of \cite[\S2.3, (9)--(10)]{extrem}, \eqref{cap} sets $Z-1=C_h$, where $C_h=\Gamma/(\Gamma A-\xi )$. The gauge polynomial is
\[
 H_g(Z,Q)=(yA-x\xi )Q[1+(A-\xi )(Z-Q)]-yAZ.
\]
Its zero near $Q=1$ is $Q_g(Z)$. Clearing the positive corner denominator gives the polar residual in (10) of that source. Hence \eqref{gauge} is $H_g(Z,1)=0$, or $Q_g(Z)=1$. Equation~\eqref{ctr} makes the two independently minimized centered costs agree.

The centered costs below specialize \cite[\S2.3, (11)]{extrem} to this chart. Set $\theta=(y-1)/x$, $\ell=(A+\xi )/2$, $t=(A-\xi )(\xi -\theta A)/(A+\xi )$, $m=A/(1-gh)$ and $n=\xi +\Gamma ghm$. Then
\[
 W_d=\frac{(\sqrt{1+t}+\sqrt{\xi +\theta A+t})^2}{\ell},\qquad
 W_{\rm alt}=\frac{2}{n+1}
 \left(\sqrt{m-\frac{(n-1)^2}{n+1}}+\sqrt{\frac{4n}{n+1}}\right)^2 .
\]
For the unrestricted trial use the corner coordinates from \cite[\S2.3, (7)--(8)]{extrem},
\[
 (X,Y)(q,v)=
 \frac{\big(Av((A-\xi )q-1),\,\xi q(1+(A-\xi )v)\big)}
      {Aq+\xi v-1}.
\]
For the unrestricted trial cost set $V_e=Z-\theta\sum X+\sum Y$, with the sums over $(q,v)=(1,Z-1),(Z-1,1)$. Write $\Phi=W_d-V_e$ on the surface. Section~\ref{sec:global} explains the tests identifying $\Phi$ with the actual gap.

Locally \eqref{cap}--\eqref{ctr} solve for $(\Gamma,s,p)$ in terms of $(h,Z,k)$. The reference conditions of \cite[\S5.1, (35)--(39)]{extrem} give $k=0$ and $\Phi_Z=0$ along the zero-release curve. For orientation, at $h=1/128$ its $(\Gamma,s,p,Z)$ is approximately $(3.37393,0.59934,0.00349,2.43113)$. The verified root boxes and their continuation select the reference throughout the interval. At a positive prescribed deficit the two pure-radius endpoints solve the equation $\Phi=\G(B_h)-\tau h^6$ and have radii $Z_-<Z(B_h)<Z_+$. Interpolate
\[
 Z=(1-r)Z_-+rZ_+,\qquad 0\le r\le1.
\]
Equations \eqref{cap}--\eqref{ctr} and the budget equation determine the remaining four coordinates. This defines the particular arc under discussion. On a smooth optimal-map branch let $\rho=\BM(K,B_h)$. Interior candidates solve
\[
 \Phi=\G(B_h)-\tau h^6,\qquad \rho_Z-\rho_k \Phi_Z/\Phi_k=0.
\]
The derivatives here are reduced derivatives on the contact surface. Intermediate radii can change optimal maps; solving this stationary equation on two proposed branches alone would leave that part of the comparison undecided.

\section{Actual gaps and optimal alignment}\label{sec:global}
Two minimizations intervene before a score can be compared. We describe the lower certificates because a feasible enclosing polygon and a feasible map give upper estimates in both problems.

\subsection{The enclosing polygons}
For consecutive tangent normals $u_1,u_2$ on the boundary of the polar, let $N_i$ enumerate its vertices and let $[\, ,\, ]$ denote determinant. Solving the two tangent equations gives the gauge of their intersection as
\[
 \max_i [N_i,u_2-u_1]/[u_1,u_2],\qquad [u_1,u_2]>0 .
\]
One can minimize among tangent polygons. At a slack side an adjacent vertex can move toward its other contact, or toward the origin if both sides are slack, to reduce cost. In the centered case move opposite vertices together. Bounded cost gives compact vertex lists and a lost vertex in a limit contributes at least one. For the cardinality bounds divide each edge of the polar hexagon into 64 bins. On a bin pair whose determinant stays positive, each fixed-facet ratio is separately linear fractional, so its minimum is attained at a corner. If the denominator can vanish, discard wholly infeasible pairs; otherwise divide a nonnegative lower bound on the numerator by the positive upper bound on the denominator. The universal lower bound one remains available, including when the numerator bound is negative. Intersections from the same polar edge are handled at its primal vertex. Take the largest valid lower price and round it down to a multiple of $10^{-6}$. A shortest walk making one unwrapped turn, allowing repeated bins, now bounds the total cost from below. The three- and five-step walks give respectively $5.918774$ and $5.969230$ for $H$. They transfer with divisor $1+h$ and exceed the four-vertex trial throughout the checked sets (about $5.8145$ at the reference for $h=1/128$). The integer recurrence is given in \texttt{hex\_pentagon.py} and explained under ``Other cardinalities in the supporting method notes. Six vertices already cost at least six.

For centered four-vertex enclosures the normals have the form $u,v,-u,-v$. Multiply the comparison by $[u,v]>0$ and split each pair of polar edges along the active gauge switches. The resulting bilinear expressions take a minimum on the cell boundary; on each straight boundary the test is quadratic. The two attaining creases reduce to scalar minima. For example, subtracting $(\sqrt{pu_0}+\sqrt{R_0})^2/c$ from $pZ+R_0Z/(cZ-u_0)$ leaves $(\sqrt p(cZ-u_0)-\sqrt{R_0u_0})^2/[c(cZ-u_0)]$. The checked side conditions ensure positive denominators and attainment.

For an unrestricted quadrilateral all four normals range independently, subject to cyclic order. Near the attaining corner the verifier takes a convex combination of smooth active gauge costs in each of the sixteen coordinate orthants. It agrees with the candidate at the corner and has strictly positive directional partial derivatives into the orthant. On the complement a subdivision of the polar edges bounds the four cost terms and their feasible directional derivatives. Original endpoints, coincident polar edges and boxes approaching a zero determinant have separate bounds. All remaining boxes must enter the certified corner neighborhood. Uniform coefficient enclosures extend these tests over the parameter panels. In particular a verifier can freeze the error in a parameter predictor at an arbitrary target point and use a polynomial surrogate with that constant error to bound the target inequality; this requires no derivative estimate for a free interval remainder. Together with direct containment and active-gauge tests these comparisons give $W=W_d=W_{\rm alt}$ and $V=V_e$ on the domains where the full tests are used.

\subsection{Absolute distance and displacement}
Write $d_H=1+h$. Consider any competitor scaled so that $H\subset MK\subset d_H H$. Together with $H\subset K\subset d_H H$ this gives $H/d_H\subset MH\subset d_H H$. Thus $L=MH/d_H$ lies between $H/d_H^2$ and $H$. At any vertex $v$ of $H$ with incident facet normals $n,m$ normalized to one, some vertex $z$ of $L$ has $(n+m)\cdot z\ge 2/d_H^2$. Both deficiencies $1-n\cdot z$ and $1-m\cdot z$ are nonnegative and sum to at most $2(1-d_H^{-2})$. Inverting the matrix with rows $n,m$ bounds $z-v$ in a cap about $v$. The six caps have disjoint, cyclically ordered rays. Since $L$ has six vertices, the matching is a dihedral relabeling. After a target symmetry the caps at $e_1,e_2$ enclose the two columns of $M/d_H$ and hence give a box for $T=M-I$.

The three outer contacts give $n\cdot Tv\le0$. For an inner contact $q$ with incident body normal $N$ and $N\cdot q=1$, the inclusion $q\in MK$ gives $N\cdot\operatorname{adj}(I+T)q\le\det(I+T)$ after relabeling makes the determinant positive. In dimension two this reduces to $-N\cdot Tq\le\det T$. The six rows have rank four and a positive linear dependence. For $\det T\le0$ they force $T=0$. Otherwise $T/\det T$ belongs to the bounded matrix polytope with right sides $(0,0,0,1,1,1)$. Enumerating four-row bases encloses its vertices in an entrywise box; interval evaluation bounds the determinant on that box. For $B_{1/128}$ the cap gives $\det T<0.00879$ and the polytope gives an upper bound below $12.321$. The certified product is below $0.109$. On every required domain the corresponding product is strictly below one, contradicting $\det(T/\det T)=1/\det T$. This proves $\BM(K,H)=1+h$ on the checked family.

For the displacement between two decagons let $f(A)$ be the maximum forward support row of $A$ and $j(A)$ the maximum reverse row of its adjugate. Central symmetry gives the projective cost $f(A)j(A)/|\det A|$. Five tight rows proposed in two groups give three within-group equalities and hence the map after a scalar normalization. Testing all rows supplies a feasible value $d_0$. For the converse normalize a competitor by $AK\subset B_h\subset d_0 AK$. At a vertex of $B_h$ with incident normals $n,m$, some transformed vertex satisfies $(n+m)Aq\ge 2/d_0$. Each individual support deficiency is at most $2-2/d_0$. Inverting the two rows puts a transformed vertex in a small box. Disjoint angular boxes force a cyclic or reversed cyclic correspondence. Intersecting the bounds from matched pairs eliminates all but the direct correspondence modulo central symmetry.

In the remaining box normalize a maximal active forward row to one. Write the map as its proposed value plus a linear function of three nonnegative within-group row differences. Seeds, proposed active rows and weights can be obtained numerically. Only the checked equalities and inequalities enter the comparison. On each choice of maximal forward and reverse rows, subtract $d_0\det A$ from the selected reverse row. Its constant term vanishes. Bounding its quadratic losses in the finite box leaves strictly positive linear coefficients for all three differences. Hence every competitor has cost at least $d_0$ and equality forces the differences to vanish. Each branch uses this test separately. For instance, at the first switch the identity map puts $S$ ahead of $P$ by about $0.096$ in score, whereas the optimal maps put it behind by about $0.000251$.

\section{Exhausting the contact arc}
\begin{proof}[Proof of Theorem~\ref{th:fixed}]
Parameterize the arc by $(r,\tau)$, allowing these two parameters to vary independently. Solve the contact and budget equations on each of the closed half-arcs $0\le r\le1/2$ and $1/2\le r\le1$. For a root system $F$, a predictor $x_0$, preconditioner $B$ and radius $\epsilon$, the verified inequalities on the entire cube are
\[
 q=\sup\|I-BF_x\|_\infty<1,\qquad
 \|BF(x_0)\|_\infty+q\epsilon<\epsilon.
\]
The map $x\mapsto x-BF(x)$ therefore has a unique fixed point in the cube. Polynomial predictors carry a uniform remainder and interval bounds use outward rounding. Restricting the two solutions to their shared side puts one in the uniqueness box of the other. The endpoint enclosures likewise agree with the pure radii. Strict concavity of $k$ in $r$, with the two exact endpoint zeros, gives positive release inside. The stationary split branches lie on these same solutions by inclusion in the contraction boxes. The enclosure and absolute-distance tests of Section~\ref{sec:global} apply on both halves.

\emph{The crux is the direction of the comparison at an unselected radius.}
At each such radius it is enough to produce a trial alignment and upper-bound its cost by a score already attained elsewhere on the arc \emph{at that same budget}. There is no requirement that the intermediate map stay in the active basis of either split maximizer. The verifier interpolates trial maps in the radius, bounds all their forward and reverse rows and forms the difference against an attained branch before evaluating its range over the budget interval. Near the proposed endpoint a strict one-sided slope gives the comparison; near a split stationary point use strict negative curvature of the feasible score bound and equality at its stationary center. Elsewhere the trial-map bound is strict. The two half-arc searches visited 235 and 129 profile rectangles, respectively, leaving zero unresolved. This excludes extra maximizing radii, including at the two transition budgets.

The verified branch comparisons have the following order. The decreasing pure branch beats its increasing counterpart throughout. Each of $D_P-D_R$, $D_S-D_R$, $D_S-D_P$ increases through zero exactly once. The zeros occur in the order $RP$, $RS$, $PS$; at the subdominant equality $\tau_{RS}$, defined by $D_R=D_S$, one has $\tau_{RS}=0.25024532107\ldots$ and $P$ leads both by about $2.49\times10^{-4}$ in normalized score. At the low endpoint $R$ wins and at the high endpoint $S$ wins. Combining these signs with the strict arc exclusions proves the first theorem.
\end{proof}

At $\tau=0.27$ the three scores are about $0.980529113259$ for $R$, $1.018099319008$ for $P$ and $1.018206594089$ for $S$. In the original distance the lead of $S$ over $P$ is between $3.99630818509983$ and $3.99630818509985$ times $10^{-13}$. A separate rational polygon comparison, using dyadic approximations followed by a sandwich transfer to the analytic polygons, confirms the sign on each side of the second switch. The two split shapes at their tie have mutual distance excess approximately $5.45627\times10^{-10}$.

\section{Following the equality curves}
\begin{proof}[Proof of Theorem~\ref{th:moving}]
Let $a,b,c$ denote the budget graphs for $RP,RS,PS$, respectively. First isolate each branch over eight rectangles, four distance intervals crossed with two budget intervals. Reduced equations enforce the moving budget in \eqref{budget}; differentiating the implicit equations includes the variation of both $B_h$ and $h^6$. On shared sides each Taylor model, including its error, lies in the other's uniqueness neighborhood. The budget-independent base used on each coarse sheet is included in a fine base panel at its midpoint. Local uniqueness and continuation identify that base with the one on which the actual reference indices were checked. Forty component joins identify the four continued branch sheets. Over this whole rectangle the checked strict bounds include
\[
 D_R-D_{R_+}>4.93\,10^{-7},\qquad
 \partial_\tau(D_P-D_R)>1.723,\qquad
 \partial_\tau(D_S-D_P)>0.0180.
\]
Thus at fixed $h$ each pair crosses at most once. Existence and location come from independently continuing its equal-score equation on seventeen closed $h$ panels. Neighboring pieces agree by inclusion at their shared endpoints. All three continued graphs include the unique root in a common small box for the nineteen-variable three-way system. This local contraction alone gives no exclusion of another meeting farther along the curves.

For that exclusion, differentiate the three equality systems along their panels. The outward lower bounds on their slope differences give
\[
 a'(h)-b'(h)>0.1974,\qquad b'(h)-c'(h)>5.7014 .
\]
Consequently $a-b$ and $b-c$ strictly increase across the whole interval. Since both vanish at the isolated triple, $a<b<c$ on its lower-$h$ side and $c<b<a$ on its upper side. Together with the increasing score differences this proves uniqueness and determines the winning branches. Direct pairwise alignment, allowing a new map for each pair, gives strictly positive distance excesses of approximately $5.28007\,10^{-9}$, $5.47870\,10^{-9}$ and $7.18233\,10^{-10}$ for $RP,RS,PS$ at the triple, respectively.

Finally restrict $h$ to $[1/119,1/118]$ on each of the three graphs. Add the increasing pure endpoint to the graph system in a joint contraction, so both endpoints of the interpolated radius refer to the same $h$. The two half-arc contractions, endpoint inclusions and trial-map comparisons now run in $(h,r)$. A subdominant equality is compared against the third branch as well. This certifies the stated moving full-arc comparison. At the triple, remove small neighborhoods of the three maximizing radii. Compactness gives strict separation on the complementary closed arc. Within those neighborhoods the endpoint slope, interior curvatures and the local active-map inequalities persist, as do the contact charts. This yields the qualitative full-arc neighborhood.
\end{proof}

\begin{figure}[htbp]\centering
\includegraphics[width=.86\linewidth]{PHASE_DIAGRAM.pdf}
\caption{The four-branch comparison in distance excess (horizontal axis, $10^3 h$) and normalized deficit. As $h$ increases through $h_\dagger$, the intervening winning region for the decreasing split closes. Full-radius coverage holds on the left boundary for $0.249\le\tau\le0.271$, along the three equality curves for $1/119\le h\le1/118$, and in a neighborhood of the tie of unspecified width.}
\end{figure}

\clearpage\section{Scope and assurance}
\paragraph{Scope and further directions.} An effective identification of the level maximizer and an entry estimate placing every potential competitor into a controlled family would be needed for a switch theorem for all decagons at these finite distances.
\paragraph{Research standard, status and verification.} The author uses his own published \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{standard}, and its readability companion \cite{guide}. The results are provisional. The companion Verification and Reproducibility Report maps the claims to the interval calculations, records the review conditions and gives the limits of the available evidence.
\paragraph{AI assistance and actual human assessment.} The author directed the research and takes responsibility for the paper. Codex assisted with the mathematics, computations and writing. ChatGPT and Claude provided adversarial AI review.
\paragraph{Tools and supporting material.} The support ZIP includes the Verification and Reproducibility Report at \path{report/verification.pdf}, the article source and instructions for replaying the calculations.
\paragraph{Reuse and corrections.} Original material is offered under CC0 1.0. Included third-party material retains its own terms. Corrections may be sent through \url{https://tally.so/r/XxVr7O}.

\end{document}